\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\hypersetup{pdftitle={The Binyamini--Novikov Conjecture on the Modular j-Function},
 pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\HH}{\mathbb H}
\newcommand{\rp}{\R_{\mathrm{rPfaff}}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\g}{\mathfrak g}
\newcommand{\Der}{\operatorname{Der}}
\newcommand{\trd}{\operatorname{trdeg}}
\newcommand{\Tr}{\operatorname{tr}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\re}{\operatorname{Re}}
\title{The Binyamini--Novikov Conjecture on the Modular $j$-Function}
\author{Christopher D. Long}
\date{16 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove that the graph of the modular invariant $j$ on any nonempty complex open subset of the upper half-plane is not definable in the restricted Pfaffian structure, as conjectured by Binyamini and Novikov. More strongly, for any local inverse $\tau$ at a regular value, the six real and imaginary parts of $\tau,\tau',\tau''$ are algebraically independent over the field generated by real analytic germs definable in that structure. The proof turns an implicit Pfaffian presentation into a descending sequence of spaces of derivations. A drop in transcendence degree would yield a real Lie subalgebra of codimension one in $\mathfrak{sl}_2(\mathbb C)$.
\end{abstract}

\section{Introduction}

Let $\HH$ be the upper half-plane and let $j$ be the modular invariant normalized by $j(i)=1728$. We identify $\C$ with $\R^2$ and allow real parameters in all definitions. Write $\rp$ for the real field expanded by the restricted Pfaffian functions. Binyamini and Novikov~\cite[\S4.3]{BN} conjectured the following statement.

\begin{theorem}\label{main}
For every nonempty open set $U\subseteq\HH$, the graph of $j|_U$ is not definable in $\rp$.
\end{theorem}

There is a stronger statement in the inverse coordinate $t=x+iy$. Let $\mathcal P_p$ be the field of fractions of the ring of real analytic germs at $p\in\C$ which are $\rp$-definable on some neighborhood of $p$.

\begin{theorem}\label{strong}
Let $\tau$ be a holomorphic germ at $p\notin\{0,1728\}$ satisfying $j(\tau(t))=t$. The six germs
\[
  \re\tau,\quad\im\tau,\quad\re\tau',\quad\im\tau',
                  \quad\re\tau'',\quad\im\tau''
\]
are algebraically independent over $\mathcal P_p$.
\end{theorem}

\begin{proof}[Deduction of Theorem~\ref{main}]
Choose $z_0\in U$ with $j'(z_0)\ne0$ and $j(z_0)\notin\{0,1728\}$. On a sufficiently small disk about $z_0$, the function $j$ is one-to-one. Intersecting a definable graph with this restriction and interchanging input and output gives a definable local inverse, contradicting Theorem~\ref{strong}.
\end{proof}

Freitag~\cite[Theorem 3.4 and Remark 3.6]{Freitag} proved that the real and imaginary parts of $j$ cannot occur together in a Pfaffian chain on a complex domain. Definability also permits projections and complements. In particular, interchanging the coordinates of a graph preserves definability, while an inverse function need not belong to a Pfaffian chain. Kesting~\cite{Kesting} studied a restriction to an imaginary interval over the real exponential field. McCulloch~\cite[\S3 and Theorem 5.3]{McC} used implicit definitions to study nondefinability, including that of $j$ on a disk in an expansion by a one-dimensional restriction of $j$. For differential-algebraic conditions on Pfaffian solutions of ordinary differential equations see Freitag, Jimenez and Nagloo~\cite{FJN}.

Our argument starts with a determinant-one fundamental matrix of the inverse Schwarzian equation. Its entries generate a field of transcendence degree six over $\R(x,y)$ by independent continuation in $t$ and its conjugate. We show that this degree persists after adjoining any finite collection of definable analytic germs. The key point is that even after implicit substitution, each successive Pfaffian equation imposes at most one linear condition on derivations preserving the preceding equations.

\section{From a definable graph to implicit equations}

A Pfaffian chain in real coordinates $s=(s_1,\ldots,s_N)$ consists of real analytic functions $u_1,\ldots,u_m$ with
\begin{equation}\label{pf}
 \partial_{s_b}u_i=P_{ib}(s,u_1,\ldots,u_i),
 \qquad 1\le i\le m,\quad 1\le b\le N,
\end{equation}
where the $P_{ib}$ are real polynomials. For restricted functions the chain is analytic on a neighborhood of a compact box and one restricts a polynomial in the coordinates and the chain to the box, extending by zero outside. This is the convention of~\cite[\S2.1.3]{BN}, up to the immaterial choice of including box faces.

We record the local presentation used below. For related implicit descriptions see Jones and Wilkie~\cite{JW} and McCulloch~\cite[\S3]{McC}. We give the details because the triangular equations will be used in the ambient variables, including the witnesses for projections.

\begin{lemma}\label{local}
Let $f$ be an $\rp$-definable real analytic tuple on an open box in $\R^2$. On a nonempty smaller open box, $f$ is a subtuple of a real analytic tuple $w=w(x,y)$ of length $l$ satisfying
\begin{equation}\label{imp}
 H(s,u(s))=0,\qquad
 \det\left(\frac{\partial}{\partial w} H(s,u(s))\right)\ne0,
 \qquad s=(x,y,w).
\end{equation}
Here $H$ is a polynomial tuple of length $l$, and $u$ is a Pfaffian chain on an open neighborhood of the relevant graph. The Jacobian in~\eqref{imp} differentiates the composite before evaluation at $w(x,y)$.
\end{lemma}
\begin{proof}
Shrink the input box so the outputs are bounded. The graph can be described by a formula on bounded cubes. To see this, flatten terms by introducing variables for their values, then encode unbounded real variables by $a\mapsto a/(1+|a|)$. Ordered field operations in these coordinates are semialgebraic. At each restricted function symbol split off the exterior zero branch. On the other branch introduce the actual bounded arguments and value, using semialgebraic relations to their encodings. Thus no analytic symbol is evaluated at a pole of a compactifying change of coordinates. Affinely rescale bounded coordinates to unit intervals.

Apply Gabrielov's complement theorem and its corollary~\cite[Theorem 1]{Gab}. The graph is the projection of a semianalytic set defined using the algebra in~\cite[Definition 1]{Gab}. This algebra uses arithmetic, coordinate substitutions and partial derivatives of the restricted analytic data. By~\eqref{pf} all functions needed in any finite presentation are polynomials in the coordinates and finitely many concatenated chains. Coordinate repetitions and affine rescalings preserve triangularity by the chain rule.

The graph of the prescribed tuple is a smooth surface. By~\cite[Lemma 3]{Gab} there is a nonempty effectively nonsingular surface upstairs on which projection to the graph has rank two. Indeed the exceptional image in that lemma has smaller dimension. Projection further to the input still has rank two. In the effectively nonsingular presentation choose $l$ equations with independent gradients at a point, where $l$ is the codimension in the full coordinate space. Their common differential kernel is the tangent plane of the surface. It contains no nonzero vector with zero input coordinates. The Jacobian in the $l$ remaining coordinates is therefore invertible. The analytic inverse function theorem on the surface supplies the required graph locally, with the original output coordinates among $w$. Undo the affine rescalings.
\end{proof}

\section{An obstruction from derivations}

Set $k=\R(x,y)$ and write $D_x,D_y$ for the two analytic partial derivatives. We work in the field of fractions of real analytic germs in $x,y$. The notation $K(Y)$ for a complex matrix means adjoining its real and imaginary entries to a real field $K$. Every real derivation acts on complex entries by fixing $i=\sqrt{-1}$.

\begin{proposition}\label{persist}
Suppose $Y$ is a real analytic $\SL_2(\C)$-valued germ at $p$ with
\begin{equation}\label{system}
 D_aY=A_aY\quad(a=x,y),\qquad
 A_a\in M_2(k(i)),\qquad
 \trd_k k(Y)=6 .
\end{equation}
Then $\trd_{\mathcal P_p}\mathcal P_p(Y)=6$.
\end{proposition}
\begin{proof}
Suppose the degree drops. The drop is witnessed by finitely many definable real analytic germs. Indeed choose a transcendence basis among the entries over $k$ and clear the denominators of a nontrivial dependence over $\mathcal P_p$. Choose common representatives on a connected open box. Use Lemma~\ref{local} for the witnessing germs and pass to a smaller box. The relation persists and a nonzero coefficient stays nonzero as a germ by the identity theorem. The same theorem preserves algebraic independence over $k$ on restriction.

At a point of this box let $s,u$ denote the coordinates and chain in Lemma~\ref{local} evaluated on the implicit graph. Put
\[
 K=k(w,u),\qquad L=K(Y).
\]
Then $\trd_K L<6$. Both fields are stable under $D_x,D_y$. For $K$ this follows by differentiating~\eqref{imp} and using~\eqref{pf} and the invertible composite Jacobian. For $L$ use~\eqref{system}. Their common field of constants for the two partials is $\R$, since a quotient of analytic germs with both partials zero is constant on an open set where the denominator is nonzero.

\subsection*{Successive restrictions on derivations}
Let $E_0=\Der_k(L,L)$ be the space of all field derivations of $L$ fixing $k$. For $1\le j\le m$ define $E_j\subseteq E_{j-1}$ by the single $L$-linear condition
\begin{equation}\label{test}
        V u_j=\sum_b P_{jb}\,V s_b .
\end{equation}
Here $P_{jb}$ is evaluated at the graph. An arbitrary field derivation need not obey an analytic chain rule, which is why we impose these conditions. We claim that
\begin{equation}\label{properties}
 [E_j,E_j]\subseteq E_j,\qquad [D_a,E_j]\subseteq E_j,\qquad
 E_m=\Der_K(L,L).
\end{equation}

For the first two assertions take $W\in E_j$ and take $V$ either in $E_j$ or equal to $D_a$. In both cases $[V,W]$ fixes $k$, since $V$ preserves $k$ and $W$ annihilates it. Both derivations satisfy all conditions~\eqref{test} through $j$, the analytic partial by the chain rule. For $h\le j$ the ordinary polynomial rule and the conditions through $h$ give
\[
 V P_{hb}=\sum_c Q_{hbc}V s_c,\qquad
 Q_{hbc}=\frac{\partial P_{hb}}{\partial s_c}
       +\sum_{\nu\le h}\frac{\partial P_{hb}}{\partial u_\nu}P_{\nu c}.
\]
The coefficients satisfy $Q_{hbc}=Q_{hcb}$, since before restriction they evaluate to commuting mixed partials of the ambient $u_h$. Consequently
\[
 [V,W]u_h-\sum_b P_{hb}[V,W]s_b
     =\sum_{b,c} Q_{hbc}(V s_c\,W s_b-W s_c\,V s_b)=0 .
\]
For the last assertion in~\eqref{properties}, apply $V\in E_m$ to $H=0$. Substitution of~\eqref{test} and $Vx=Vy=0$ gives the composite Jacobian in~\eqref{imp} times $Vw$ equal to zero. Hence $Vw=0$ and then $Vu=0$. The reverse inclusion is immediate.

\subsection*{The matrix images}
Write $\g=\mathfrak{sl}_2(\C)$ as a six-dimensional real Lie algebra, and set
\[
 \Phi(V)=Y^{-1}V(Y),\qquad M_j=\Phi(E_j)\subseteq L\otimes_\R\g .
\]
Differentiating $\det Y=1$ gives $\Tr\Phi(V)=0$. The map $\Phi$ is $L$-linear. We have
\begin{equation}\label{dim}
       \dim_L M_0=6,\qquad \dim_L M_m=\trd_K L<6 .
\end{equation}
Indeed for any finitely generated field extension in characteristic zero, derivations can take arbitrary values on a transcendence basis and extend uniquely through the separable algebraic part. For $M_0$, choose six independent real coordinates of $Y$ over $k$ and extend them to a transcendence basis of $L/k$. Their derivatives can be prescribed freely, so the image has dimension at least six. For $M_m$, the map is injective on $\Der_K(L,L)$ because the entries of $Y$ generate $L$ over $K$.

Every $M_j$ is stable under entrywise $D_x,D_y$. Indeed $V A_a=0$ for $V\in E_0$, so~\eqref{system} yields
\begin{equation}\label{horizontal}
 D_a\Phi(V)=-Y^{-1} A_a V(Y)+Y^{-1}D_a(V(Y))=\Phi([D_a,V]).
\end{equation}
By~\eqref{properties} the right side is in $M_j$ when $V\in E_j$. The dimension of $M_j$ drops by at most one at each step, by~\eqref{test}. Thus~\eqref{dim} gives a hyperplane $M_j$. Write its defining row in a fixed real basis of $\g$ as $\lambda$, normalizing one coordinate to $1$. For $v\in M_j$ we have $(D_a\lambda)v=0$ by stability. Thus $D_a\lambda$ is a multiple of $\lambda$ and is zero in the normalized coordinate. It vanishes. Hence $\lambda$ is real and $M_j=L\otimes_\R\mathfrak h$ for the real hyperplane $\mathfrak h=\ker\lambda$ in $\g$.

For $X,Z\in\mathfrak h$ take $V,W\in E_j$ with $\Phi(V)=X$ and $\Phi(W)=Z$. The entries of $X,Z$ are constant. From $VY=YX$ and $WY=YZ$ we obtain
\[
                  \Phi([V,W])=XZ-ZX .
\]
By~\eqref{properties} this belongs to $M_j$, hence to $\mathfrak h$ since it is constant. We have obtained a real Lie subalgebra of codimension one.

\subsection*{The contradiction}
The invariant pairing $(B,C)\mapsto\re\Tr(BC)$ is nondegenerate on $\g$. Choose $0\ne B\in\mathfrak h^\perp$. Invariance implies $[\mathfrak h,B]\subseteq\mathfrak h^\perp$, whence $\ad B$ has real rank at most two. But the centralizer of a nonscalar complex two-by-two matrix in $M_2(\C)$ is the span of $I,B$ over $\C$, as one sees in Jordan form. Its traceless part has complex dimension one. Thus $\ad B$ on $\g$ has real rank four, a contradiction.
\end{proof}

\section{The inverse modular function}

We now prove Theorem~\ref{strong}. For a locally univalent holomorphic function $f$, write
\[
 S(f)=\frac{f'''}{f'}-\frac32\left(\frac{f''}{f'}\right)^2,\qquad
 q(t)=\frac{t^2-1968t+2654208}{2t^2(t-1728)^2}.
\]
The modular invariance of $j$ and its Schwarzian equation are recalled in~\cite[\S2]{FS}. Since $S(j)+q(j)(j')^2=0$, the chain rule applied to $j\circ\tau$ gives $S(\tau)=q(t)$. Choose a local holomorphic square root and put
\[
 u=(\tau')^{-1/2},\qquad v=\tau u,\qquad
 Y=\begin{pmatrix}u&v\\u'&v'\end{pmatrix}.
\]
We have $uv'-u'v=\tau'u^2=1$. Differentiating $u'/u=-\tau''/(2\tau')$ gives $u''=-qu/2$, and $v''=-qv/2$ follows from $\tau''u+2\tau'u'=0$. Thus
\begin{equation}\label{schw}
  D_xY=A Y,\qquad D_yY=i A Y,\qquad
  A=\begin{pmatrix}0&1\\-q(t)/2&0\end{pmatrix}.
\end{equation}

\begin{lemma}\label{generic}
The real and imaginary entries of $Y$ generate a field of transcendence degree six over $\R(x,y)$.
\end{lemma}
\begin{proof}
First we check the complex monodromy. For any
$\gamma=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\in\SL_2(\Z)$ join $\tau(p)$ to $\gamma\tau(p)$ in $\HH$ by a path avoiding the zeros of $j'$ and the inverse images of $0,1728$. This is possible because the excluded set is closed and discrete in $\HH$, and the endpoints are regular by modular invariance. Its $j$-image is a loop along which the inverse germ continues to $\gamma\tau$. The derivative of the new branch is $\tau'/(c\tau+d)^2$. Therefore continuation of $Y$ gives
\[
              Y\longmapsto \pm Y
                      \begin{pmatrix}d&b\\c&a\end{pmatrix}.
\]
In particular the monodromy contains, up to sign, the upper and lower elementary unipotents with parameter one. Squaring removes the signs. Taking all powers shows that the Zariski closure contains both complex unipotent one-parameter subgroups. They generate $\SL_2(\C)$ by elementary row operations.

Now clear denominators in a real polynomial relation among the real and imaginary entries of $Y$ over $\R(x,y)$. Complexify $x,y$ and make the invertible linear changes from $(x,y)$ to $(t,s)=(x+iy,x-iy)$ and from real and imaginary entries to the two matrices
\[
                      Y(t),\qquad Y^c(s)=\overline{Y(\bar s)} .
\]
The relation becomes a holomorphic identity in two independent variables, by uniqueness from the real slice. At any nearby pair of base points, continue the identity along loops in the first variable with the second fixed, and then along loops in the second with the first fixed. The continued values are Zariski dense in $\SL_2(\C)\times\SL_2(\C)$, since each factor has the dense monodromy just proved. Hence at each such pair the relation holds identically on the product. As its coefficients are polynomial in $t,s$, it holds there over $\C(t,s)$ as well. The product has dimension six, with the vanishing ideal generated by the two determinant equations. The changes of variables are invertible and adjoining $i$ is algebraic, giving the claimed real transcendence degree.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{strong}]
Apply Proposition~\ref{persist} to~\eqref{schw} using Lemma~\ref{generic}. Over $\mathcal P_p$ the entries still have transcendence degree six. They are algebraic over the field generated by the real and imaginary parts of $\tau,\tau',\tau''$, by the displayed formulas for $u,v,u',v'$. Conversely,
\[
 \tau=v/u,\qquad \tau'=u^{-2},\qquad \tau''=-2u'/u^3 .
\]
The six asserted generators therefore have transcendence degree six.
\end{proof}

\section{The role of the complex domain}

The two continuations in Lemma~\ref{generic} take place before adjoining the definable germs. The proof requires no definability of analytic continuation. Restriction to a real interval removes the independence of the two variables. In fact a locally univalent \emph{real} solution $f$ of $S(f)=q$ on a real interval away from the poles is locally restricted Pfaffian. After adjoining the reciprocal of the polynomial denominator of $q$, use the chain
\[
 r=f''/f',\qquad a=f',\qquad f,\qquad
 r'=q+\tfrac12 r^2,\quad a'=ra,\quad f'=a.
\]
Its inverse is locally definable. The same argument applies when a complex fractional linear change makes an inverse branch real on an interval, by invariance of the Schwarzian. Theorem~\ref{main} concerns precisely the complex open-set question in~\cite[\S4.3]{BN}.

\begingroup\small\raggedright

\endgroup
\end{document}